\documentclass[12pt]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.35in,textheight=7.65in,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Covariance reflections and recovery of Gaussian mixtures from four moments}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{exa}[thm]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\br}[2]{\langle #1,#2\rangle_w}
\newcommand{\one}{\mathbf 1}

\title{Covariance reflections and recovery of Gaussian mixtures from four moments}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A generic mixture of $k\ge n+2$ Gaussians in $n$ variables admits a second set of covariances with the same weights, means and moments through order four. A weighted reflection gives the ambiguity, which persists for positive mixtures on a real open set. At $k=n+2$ the generic complex fibre modulo permutations has even cardinality whenever finite, which occurs exactly in dimensions at least seven. In the other direction we recover a generic mixture of $k$ components, even against shorter representations, if $h=n-k+1\ge3$ and $(h+1)(h+2)\ge6(k-1)$. The cubic locates candidate planes and the quartic selects the plane of the means. We also give exact real tests for two components and sharp amplitude thresholds for prescribed third moments.
\end{abstract}

\tableofcontents

\section{How much of the mixture survives?}
The first four moments of a probability distribution usually leave enormous freedom. For a finite Gaussian mixture, the dependence of these moments on the component parameters is especially rigid. For example, fix three univariate means $-1,0,1$ and equal weights. Starting with variances $1,1,1$, change them to
\[
       1/3,\qquad 7/3,\qquad 1/3 .
\]
Both distributions have zero odd moments, variance $5/3$ and fourth moment $23/3$. In one variable the coincidence can seem a consequence of having too few measurements. In seven variables, nine Gaussians have $323$ free parameters and one observes $329$ nonconstant moments. The same ambiguity survives even here, and even after one gives the observer all nine means and weights.

This paper asks two questions about the map taking a mixture to its moments. When can one recover the parameters? How many components are needed to realize the data? The answers are related. To rule out a shorter representation we can sometimes force the span of the mean differences in every representation of bounded length. In the opposite direction, even a minimum-length representation can admit a continuous family of alternative parameters.

\subsection{Conventions}
The component covariances vary independently. We regard two lists as equivalent when they differ by a permutation. The complex model is algebraic, with symmetric matrices and bilinear pairings throughout. A generic assertion holds on a nonempty Zariski open subset of the indicated irreducible parameter space. Generic moment data are taken in the image, relative to its Zariski closure. We work with actual decompositions, so a limiting expression involving divergent parameters does not count as a representation.

In the positive model every covariance must be strictly positive definite. We distinguish generic uniqueness in the complex model, uniqueness for a generic positive input against all complex alternatives, and ambiguity on a nonempty open set of real inputs. The last statement can disprove almost-everywhere uniqueness without proving almost-everywhere ambiguity.

\subsection{Main results}
\begin{thm}[Recovery and ambiguity]\label{main}
Let $k\ge2$ and $n\ge1$.
\begin{enumerate}
\item If $k\ge n+2$, a generic complex mixture has a different representation with unchanged weights and means and all moments through degree four unchanged. A nonempty Euclidean open set of positive mixtures has this property with positive partners.
\item For $k=n+2$, whenever the generic complex fibre is finite, its cardinality modulo permutations is even. The fibre is finite exactly for $n\ge7$.
\item If $h=n-k+1\ge3$ and
\[
 (h+1)(h+2)\ge6(k-1),
\]
the generic complex mixture is unique among representations of length at most $k$. This includes a generic positive mixture tested against complex alternatives.
\end{enumerate}
\end{thm}
For the first two parts the relevant quadratic forms are the second moments of the components. The fourth moment sees a weighted sum of their squares. The lower moments impose linear constraints on them. The constraints still leave room for a sign change at precisely one more component than the largest affine simplex.

For the third part we turn to a different subspace. In the space of directions, take the common kernel of all centered means. Its dimension is at least $h$. The cubic moment vanishes there. When the inequality is strict a general cubic of this kind singles out the required plane. At equality the proof must allow a finite collection of alternatives. A variation of the covariances preserving the cubic will separate these planes by the fourth moment.

Write $k_4(n)$ for the largest number of components generically identifiable over $\C$ from degrees through four. One component is always identifiable. Thus for $n\ge4$, with
\[
 h_*=\min\{h\in\mathbb Z:h\ge3,\ (h+1)(h+2)\ge6(n-h)\},
\]
we obtain
\[
 n+1-h_*\le k_4(n)\le n+1,\qquad
 h_*=\sqrt{6n}+O(1).
\]
The estimate follows by solving $h^2+9h+2-6n\ge0$. We need no monotonicity assumption about identifiability as a function of $k$. The bounds leave the behaviour near $k=n+1$ unresolved.

\subsection{Relation to earlier work}
Am\'endola, Faug\`ere and Sturmfels \cite{afs} develop the moment varieties of Gaussian mixtures. Am\'endola, Ranestad and Sturmfels \cite{ars} distinguish finite recovery from unique recovery and formulate a prediction for the dimension in degree four (Conjecture 21). Dimension controls whether a general fibre is finite. Even the exact dimension cannot distinguish an invisible sign from uniqueness. Graham's work \cite{g4} gives a large-dimensional range where one can combine dimension with our sign calculation. Below we give both a short deduction from his defect-one formula and a direct adaptation of his dimension induction. The rotation directions in component space integrate the skew relations in his work. The sign in a one-dimensional complement persists when the space of skew directions is zero.

Blomenhofer \cite{b} treats high-dimensional identification with sixth moments and discusses relations in degree four. In particular, relations among squares of quadrics are already natural for the homogeneous problem. Our reflection must also preserve degrees two and three, and the positive result uses the coupling of those degrees with degree four. For a model with a single common covariance the relations change substantially. See \cite{homo} for that model. The partners we construct need not respect a common covariance, diagonal restrictions, or prescribed covariance eigenvalues.

At degree three Graham \cite{g3} connects minimum length with the least number of products of linear and quadratic forms representing the cubic. His positive result leaves a choice between two consecutive lengths. We study the transition between them as the cubic grows at fixed covariance. For $xyz$ the threshold is $6$, and for $xy^2$ it is $3\sqrt3$ in whitened coordinates. The second example shows that the longer length can already be necessary in the plane. We prove the realization bounds directly to make clear the strict positivity required at the transition.

\subsection{Directional data}
For a list of vectors $\mu_j$, symmetric matrices $\Sigma_j$ and weights $w_j$ of sum one, put
\[
 a_j(x)=\mu_j^{\mathsf T}x,\qquad
 q_j(x)=x^{\mathsf T}\Sigma_jx.
\]
The formal series
\[
 \sum_j w_j\exp(ta_j+t^2q_j/2)
       =\sum_{d\ge0}m_d(x)t^d/d!
\]
defines the raw moments in the complex model. For real Gaussians the identity follows by projection and the univariate Gaussian integral. The coefficient of $x^\alpha$ in $m_d$, for $|\alpha|=d$, is the mixed moment multiplied by $d!/\prod_i\alpha_i!$. Thus equality as polynomials gives equality of the complete data, with no choice of tensor flattening. In particular, the number of measurements of orders zero through four is $\binom{n+4}{4}$ by counting monomials.

Moving the origin by the known mean applies a triangular change of data with diagonal one, by the binomial theorem. This is useful because the discrete measure of the component means then has first moment zero. We reserve raw coordinates for operations keeping those means fixed.

\section{Moment coordinates}

Use directional moment forms. Subtract the given mixture mean \(\mu\), and denote by \(C,T,K\) the variance, third central moment and fourth cumulant. The central fourth moment is \(K+3C^2\). These coordinates determine all moments through degree four by polarization and translation. A \(k\)-component mixture has normalized weights \(w_j\), mean deviations \(\ell_j\) and symmetric covariance forms \(A_j\). Over \(\mathbb C\), require the weights to be nonzero and use the polynomial Gaussian moment formulas. Over \(\mathbb R\), require positive weights and \(A_j\succ0\).

Define the centered conditional second moments \(B_j=A_j+\ell_j^2-C\). Then the identities are
\[
 \sum_j w_j=1,\qquad \sum_j w_j\ell_j=0,\qquad
 \sum_j w_j B_j=0,
\tag{1}
\]
\[
 T=3\sum_j w_j\ell_j B_j-2\sum_j w_j\ell_j^3,\qquad
 K=3\sum_j w_j B_j^2-2\sum_j w_j\ell_j^4 .
\tag{2}
\]
Indeed, the directional conditional moments in degrees two, three and four are \(A_j+\ell_j^2\), \(3\ell_j A_j+\ell_j^3\) and \(3A_j^2+6A_j\ell_j^2+\ell_j^4\). Substitution gives (1) and (2). The real case follows from Gaussian expectations. The same identities define the complex parametrization.

\section{An orthogonal action on conditional moments}
Return temporarily to raw coordinates and set $S_j=q_j+a_j^2$. Regard $S=(S_1,\ldots,S_k)$ as a vector of quadrics on direction space. Use the symmetric bilinear form
\[
 \br{u}{v}=\sum_j w_ju_jv_j
\]
on component space, extended by polynomial linearity. It is nondegenerate because every weight is nonzero. Taking coefficients in the exponential gives
\begin{align*}
 m_1&=\br{\one}{a},&m_2&=\br{\one}{S},\\
 m_3&=3\br{a}{S}-2\br{\one}{a^3},\\
 m_4&=3\br{S}{S}-2\br{\one}{a^4}.
\end{align*}
Powers of a vector are coordinatewise. The cancellation of $a_j^2S_j$ in the last identity accounts for the large symmetry.

Let $E$ be the span of $\one$ and the $n$ coefficient vectors of $a$. Its orthogonal complement is
\[
 F=\{f:\textstyle\sum_j w_jf_j=0,\ 
                    \sum_j w_jf_j\mu_j=0\}.
\]
Every isometry of component space fixing $E$ pointwise acts on the list of second moments $S$. The formulas show that this action preserves all observations through degree four. To return to parameters, subtract $a_j^2$ from the resulting $j$th entry. This step can move each covariance by a different matrix.

\subsection{The reflection and its domain}
For $f\in F$ define $\tau=\br f f$ and $\Pi=\br f S$. When $\tau\ne0$, set
\[
      q_j'=q_j-\frac{2f_j}{\tau}\Pi .
\]
This sends $S$ to its reflection across $f^\perp$. Indeed the new $\Pi$ equals $-\Pi$, the terms added to $\br S S$ sum to
\[
 -4\Pi^2/\tau+4\tau\Pi^2/\tau^2=0,
\]
and the operator is the identity on $E$. The transformation squares to the identity and depends only on the line through $f$. A nonzero complex vector can have square zero, which explains the domain condition.

\begin{proof}[Proof of Theorem \ref{main}, part 1]
Where the first $n+1$ columns $w_j(1,\mu_j)$ are independent, take the relation with coefficient $1$ on column $n+2$ and zero on all subsequent columns. Solving this square linear system makes $f$ rational in the weights and means. Pairwise distinct means, $\tau\ne0$ and $\Pi\ne0$ are open conditions here. To see that they hold simultaneously, choose distinct real means with the stated independence and positive weights. Then $\tau>0$. Varying $q_{n+2}$ changes $\Pi$ with coefficient $w_{n+2}\ne0$. Thus its vanishing is a proper linear-affine constraint.

On this open set the reflection changes a covariance. Any relabelling preserving the ordered means must be the identity. The reflected parameters therefore give a different unordered mixture.

For the positive assertion take the real choices above and add $bI$ to every covariance, viewing $I$ as the sum of coordinate squares. Orthogonality to $\one$ keeps $\Pi$ fixed. For large $b$ this makes both lists positive definite by the lower eigenvalue bound for each of the finitely many matrices. The defining linear system for $f$ remains invertible in a neighbourhood. Continuity of its solution and openness of positive definiteness give the stated real open set.
\end{proof}

\begin{exa}
For the introductory triple, $f=(1,-2,1)$, $\tau=2$ and $\Pi=(2/3)x^2$. The reflected variances follow immediately. The two sixth moments differ. Indeed the component sixth moment at mean $a$ and variance $q$ is
\[
 a^6+15a^4q+45a^2q^2+15q^3.
\]
The original average is $167/3$, whereas the reflected average is $(2(1+5+5+5/9)+15(7/3)^3)/3$. Both fifth moments vanish by symmetry.
\end{exa}

\subsection{How much freedom comes from rotations?}
Suppose the means span affinely and the restriction to $E$ is nondegenerate, as is automatic over $\R$ with positive weights. Then component space is $E\oplus F$ and $d=\dim F=k-n-1$. Project the coefficient vectors of $S$ to $F$. Denote their span by $U$. Write $b=\binom{n+1}{2}$.

\begin{prop}\label{orbit}
Generically $U$ is nondegenerate of dimension $r=\min(d,b)$. The space of parameters obtained by the orthogonal action has dimension
\[
 \binom d2-\binom{d-r}2.
\]
For a positive input with $d\ge2$ and $U\ne0$, there is a nonconstant real analytic curve of positive partners through the input.
\end{prop}
\begin{proof}
The $b$ coefficient vectors vary freely because the covariance matrices are unrestricted. Full possible rank and nonsingular Gram matrix on a basis hold on a nonempty open set, by choosing orthogonal vectors of nonzero norm. Over $\C$, an orthonormal basis exists by diagonalization and rescaling. The pointwise stabilizer of the coefficient vectors in $O(F)$ is precisely $O(U^\perp\cap F)$. In dimension $t$ the orthogonal group has dimension $\binom t2$. For instance, the derivative of $M\mapsto M^{\mathsf T}M$ at the identity sends $D$ to $D+D^{\mathsf T}$, surjecting onto symmetric matrices. Translation gives the same dimension at every point. The fibres of the orbit map are cosets of the stabilizer, proving the dimension formula. For real data choose a plane through one nonzero projected coefficient vector in $F$ and rotate it. Small angles preserve strict positivity by continuity. When means are distinct these arbitrarily close lists also represent distinct unordered parameters.
\end{proof}

For $d\le b$ the dimension is $\binom d2$, the term appearing in fourth-order defect counts. The action alone gives a lower bound on fibre dimension. For example, in one variable with four components the number of free parameters after normalization is $11$ and one observes only four scalars. The one-dimensional rotations cannot account for all seven or more dimensions lost.

\subsection{What is fixed by the first normal constraints?}
Fix the weights and means. Suppose in addition to the observations one knows the entire $E$-projection of $S$. The remaining equation takes the form
\[
    Z_1^2+\dots+Z_d^2=R
\]
in a chosen orthonormal basis of $F$, with prescribed quartic $R$ and unknown quadrics $Z_i$. This extra information can be stronger than knowing $m_3$, since $\br a S$ multiplies the coefficient quadrics by linear forms and sums them.

\begin{prop}
With this extra projection specified, $d=1$ gives exactly one orbit. For $d=2$ over $\C$ the same conclusion holds if $R$ is a product of two nonproportional irreducible quadrics.
\end{prop}
\begin{proof}
For the first assertion $Z_1^2=W_1^2$ in a polynomial domain implies $W_1=\pm Z_1$. For the second write
\[
 R=(Z_1+iZ_2)(Z_1-iZ_2).
\]
Unique factorization forces another such pair to agree up to interchange and multiplication by reciprocal nonzero constants. Interchanging the factors changes the sign of $Z_2$. Scaling by reciprocal constants preserves the product in the two coordinates, hence the original quadratic form $Z_1^2+Z_2^2$. Both operations belong to the orthogonal group.
\end{proof}
Over the positive real model with $d=2$ and irreducibility over $\C$ as above, conjugacy of the two factors forces the scaling constant to have modulus one. Thus the action is real. The admissible part of its orbit can be cut down by the covariance inequalities.

\section{Finite fibres and a fifth observation}
\begin{proof}[Proof of the parity assertion of Theorem \ref{main}]
At $k=n+2$ the line $F$ is unique on the affine spanning locus. Its reflection commutes with relabelling since changing a generator leaves the formula unchanged. On the open set where means are distinct, $F$ is nondegenerate and $\Pi\ne0$, the reflection has no fixed point modulo permutations. It preserves this open set.

Let the normalized moment map be generically finite onto its image. The source is irreducible and has the dimension of the image closure. The excluded parameters lie in a proper closed subset of the source whose image has strictly smaller dimension. Removing its image closure ensures that the entire fibre is in the open set. After also restricting to nonempty finite fibres, the reflection partitions unordered points into pairs. This proves evenness for actual distinct points.

For finiteness one may use the unnormalized map that records total mass and allows every weight to vary freely. Away from total mass zero it is equivalent to the normalized map times the identity on nonzero scalars, by dividing all weights and all moment coordinates by total mass. Its source dimension is $k\binom{n+2}{2}$. Full column rank at a single point gives generic finiteness, by the dimension theorem or by applying local inversion to the corresponding square submap in characteristic zero.

Appendix \ref{app} gives full ranks for $7\le n\le16$. The next subsection supplies the extension to every $n\ge7$. Conversely the ratio
\[
 \frac{\binom{n+4}{4}}{\binom{n+2}{2}}
      =\frac{(n+4)(n+3)}{12}
\]
is less than $n+2$ for $1\le n<7$. In these dimensions the source has larger dimension than the ambient data and the generic fibre cannot be finite.
\end{proof}

\subsection{Two ways to propagate the rank calculation}
First, Graham's defect-one theorem \cite[Theorem 1(2)]{g4} implies the required rank for all $n\ge8$ immediately. Indeed the free-weight Jacobian for $n+3$ components then has nullity one generically, since the normalized image has dimension $(n+3)\binom{n+2}2-2$ and allowing mass adds one dimension. Its columns come in blocks, one per component, and deleting any one block gives the Jacobian for a mixture of $n+2$ components. If the latter generically had a kernel vector, a general larger list would have a nonzero kernel vector vanishing on the deleted block, for every choice of block simultaneously. As the larger kernel is a line, it would vanish on every block. This is impossible.

Here is a second proof that confines the computation to $n=7$. We detail the specialization of Graham's lifting argument \cite[Lemmas 6 and 7]{g4} to the diagonal $k=n+2$. This makes the finite calculation needed here independent of the computation for the neighbouring diagonal. The input about general quadrics will also be proved below.

\begin{lem}
Let $n\ge7$, $k=n+2$. Full generic column rank for the free-weight map at $(n,k)$ implies full generic column rank at $(n+1,k+1)$.
\end{lem}
\begin{proof}
Homogenize the moments with one new formal variable $z$. The polynomial of a component of unit weight becomes
\[
 F=(z+l)^4+6(z+l)^2q+3q^2,
\]
where $l$ and $q$ are its mean and covariance forms. This encodes the original moments in the coefficients of $z^{4-d}$ multiplied by $\binom4d$. Put $a=z+l$, $B=a^2+q$ and $H=a^3+3aq$. The Jacobian columns at a nonzero weight, up to nonzero factors, are
\[
          F,\qquad x_j H,\qquad x_j x_h B\quad(j\le h).
\]
Indeed differentiation with respect to $l,q$ gives $4H,6B$. The rank at arbitrary nonzero weights is therefore the rank at unit weights.

Choose the old components generally, so their old columns are independent. We can also require that for $g_i=l_i^2+q_i$ all the cubics
\[
              x_jg_i,\qquad l_i^3
              \quad(1\le i\le k,\ 1\le j\le n)
\]
are independent, where each $l_i^3$ occurs once. For this, $g_i$ can be chosen independently of $l_i$. General $g_i$ have independent linear multiples by the incidence proof in Section \ref{linmult} below with dimension $n$ and $k$ quadrics. The quotient of cubics by those multiples has dimension at least $k$, because
\[
            \binom{n+2}{3}\ge(n+2)(n+1)
\]
for $n\ge7$. Cubes of linear forms span the full space by polarization, hence also the quotient. Choose $k$ independent images successively. Independence is an open condition, so it holds simultaneously with full old rank.

Write $y$ for the added direction coordinate. Keep all old parameters independent of $y$, including zero coefficients involving $y$ in the old covariances. Choose the added component with $l=y$, $q=y^2$. Denote its three polynomials by $F_*,H_*,B_*$. Then
\begin{align*}
 B_*&=z^2+2zy+2y^2,\\
 H_*&=z^3+3z^2y+6zy^2+4y^3,\\
 F_*&=z^4+4z^3y+12z^2y^2+16zy^3+10y^4 .
\end{align*}
Take a relation on the enlarged list. Set $z=0$ and take the coefficient of $y$. All columns of the added component vanish under this operation. The old components contribute $x_jg_i$ from the mixed covariance columns and $3l_i g_i-2l_i^3$ from the new mean columns. The independence just proved eliminates all these coefficients, since $l_i g_i$ is a linear combination of the $x_jg_i$.

The remaining old columns have degrees zero or two in $y$. We can thus isolate the new columns by using coefficients of degrees one, three and four. In the order $F_*,yH_*,y^2B_*$ the coefficients of $z^3y,zy^3,y^4$ form the matrix
\[
      \begin{pmatrix}4&1&0\\16&6&2\\10&4&2\end{pmatrix}
\]
of determinant $4$. For each $j$ the columns $x_jH_*,x_jyB_*$ on $z^2yx_j,y^3x_j$ give
\[
              \begin{pmatrix}3&1\\4&2\end{pmatrix}
\]
of determinant $2$. Finally $x_jx_hB_*$ has coefficient $2$ on $zyx_jx_h$. These tests kill every new-component column. At $z=0$ the coefficient of $y^2$ now involves only the forms $g_i$, which are independent. This removes the remaining added covariance columns of the old components. What remains is the original relation, which is zero by hypothesis.

The specialization uses singular covariances. That is legitimate because a polynomial minor nonzero anywhere is nonzero on a dense open set. This proves the induction step.
\end{proof}

Together with the first determinant in Appendix \ref{app}, induction proves the finiteness assertion in Theorem \ref{main}. The other determinants are direct checks in intermediate dimensions. For $n\ge7$ deleting further component blocks also gives generic finiteness at every smaller length. It follows in particular that a generic mixture of $n+2$ components has minimum length $n+2$, since the images of the shorter maps have strictly smaller dimension. Its ambiguity cannot be attributed to splitting a component of a shorter list.
At $k=n+2$, moments through order three always have fewer coordinates than parameters because $(n+3)/3<n+2$. Consequently, in the finite ranges just proved, four is exactly the minimum order for generic finite recovery and at least five is required for unique recovery. There is no inference here that the generic number of unordered decompositions is two.

\subsection{Separating the two signs}
The next moment gives a particularly simple comparison of partners. Put $S_0=S-f\Pi/\tau$ and $z=\Pi/\tau$. Write $m_5^\pm$ for the observations from $S_0\pm fz$ with the same means.
\begin{prop}\label{sign}
We have
\[
 m_5^+-m_5^-=20 z\br f{3aS_0-2a^3}.
\]
When $k=n+2$, any one prescribed nonzero real direction generically separates the two signs by its fifth moment.
\end{prop}
\begin{proof}
The conditional fifth moment is
\[
 a_j^5+10a_j^3 q_j+15a_j q_j^2
    =6a_j^5-20a_j^3 S_j+15a_j S_j^2 .
\]
Taking the odd part in $z$ gives the identity, with a factor two for the difference.

By changing coordinates it suffices to test the first direction. Take equal weights and means $0,e_1,\ldots,e_n,2e_1$ in that order. A generator has entries $1,-2,1$ on the positions corresponding to $0,e_1,2e_1$ and zero elsewhere. Set $S_0$ equal to a common multiple of $I$ on each entry and take $z=I$. Then $\br f{aS_0}=0$ and $\br f{a^3}$ in the first direction equals $6/k$. This gives a nonzero difference. A large enough common multiple makes both lists positive definite. The rational expression is consequently nonzero generically.
\end{proof}
The direction can be fixed before seeing the mixture. Separation here concerns the reflection pair only. The symmetric introductory example explains why it cannot hold pointwise. In the situation of the preceding projection test with $d=1$, the pair exhausts the choices, so one scalar fifth moment gives complete generic recovery with that side information.

\subsection{An exact error bound for choosing a sign}
Suppose the two candidates have already been computed from exact lower data and the measured fifth moment in direction $x$ is within $\epsilon$ of its true value. If
\[
 10|z(x)|\,|\br f{3aS_0-2a^3}(x)|>\epsilon ,
\]
nearest-candidate comparison is correct by the triangle inequality. When the inequality fails, the midpoint of the two predictions has error at most $\epsilon$ for either candidate. Hence the bound is sharp under deterministic errors for this binary decision. It gives no robustness guarantee for estimating the candidates themselves.

\section{Recovering a simplex of means}

Consider \(k=s+1\) components whose mean deviations span dimension \(s\). Let \(H\) be the common kernel of the mean deviations, and choose a complementary space \(N\) of dimension \(s\). Write inputs as \(x+y\) with \(x\in H\), \(y\in N\). Let \(Q_1,\ldots,Q_s\) be the coefficient quadratics of the part of \(T(x+y)/3\) of bidegree \((2,1)\) in \(x,y\), in fixed normal coordinates \(y_1,\ldots,y_s\). The following conditions suffice for identifiability up to permutation and minimum length \(k\).

\begin{enumerate}\item The only \(h\)-dimensional subspace on which \(T\) vanishes is \(H\), where \(h=n-s\).
\item The linear map \((L_1,\ldots,L_s)\mapsto\sum_i Q_i L_i\) on tuples of linear forms on \(H\) is injective.\end{enumerate}

Both conditions can be recognized from a candidate \(H\) and the given moments. Every representation with at most \(k\) components has a common kernel of dimension at least \(h\) on which \(T\) vanishes by (2). Condition 1 forces that kernel to be \(H\), since a larger space would contain more than one \(h\)-plane. Thus every such representation has mean span of dimension \(s\) and has exactly \(k\) components, and we can use the same complementary \(N\) in comparing them.

Condition 2 implies linear independence of the \(Q_i\) as well as independence of the products \(Q_iQ_j\) for \(i\le j\). For the products, differentiate any constant-coefficient quadratic relation in the \(Q_i\). Its derivative in any coordinate is a linear syzygy. All the resulting linear coefficients must vanish by condition 2, so each corresponding linear combination of the \(Q_i\) is constant, hence zero by homogeneity. Independence of the \(Q_i\) proves that every coefficient of the initial relation is zero.
Identify each \(\ell_j|_N\) with a column vector \(l_j\) satisfying \(\ell_j(y)=y^{\mathsf T}l_j\). Write
\[
 V=\sum_j w_j l_jl_j^{\mathsf T}.
\]
The augmented vectors \(u_j=(1,l_j)\) form a basis of dimension \(s+1\). The \(\ell_j\) span dimension \(s\), and their dependence \(\sum w_j l_j=0\) is unique up to scale and has coefficient sum \(1\). Consequently the matrix \(\sum_j w_j u_ju_j^{\mathsf T}\) is invertible, and it is the block diagonal matrix with blocks \(1,V\). In particular \(V\) is invertible, including for the complex parametrization.

\subsection{Solving for the conditional second moments}
The map \(b\mapsto\sum_j w_j l_j b_j\) on tuples with \(\sum_j w_j b_j=0\) is an isomorphism onto the normal coefficient space. If its value is \(z\), its inverse is \(b_j=l_j^{\mathsf T}V^{-1}z\), by (1) and the definition of \(V\). Write \(B_j(x,y)\) for the symmetric polarized bilinear form of the quadratic \(B_j\), and put
\[
 Q(x)=\sum_j w_j l_j B_j(x),\quad
 P(x,y)=\sum_j w_j l_j B_j(x,y),\quad
 R(y)=\sum_j w_j l_j B_j(y).
\]
The first identity for \(T\) in (2) recovers \(Q\) from bidegree \((2,1)\) as in the statement. Applying the inverse to each of the three tuples of covariance polynomials shows that their quadratic products are expressed with \(V^{-1}\). Comparing bidegrees of \(K\) gives
\[
 \begin{aligned}
 K_{4,0}(x)&=3Q(x)^{\mathsf T}V^{-1}Q(x),\\
 K_{3,1}(x,y)&=12Q(x)^{\mathsf T}V^{-1}P(x,y),\\
 K_{2,2}(x,y)&=6Q(x)^{\mathsf T}V^{-1}R(y)+12P(x,y)^{\mathsf T}V^{-1}P(x,y).
 \end{aligned}
\tag{3}
\]
The pure fourth powers of the means contribute only to bidegree \((0,4)\). Independence of the quadratic products recovers all entries of \(V^{-1}\) from the first identity, including the off-diagonal entries by dividing by two. Condition 2 recovers \(P\) from the second. Independence of the \(Q_i\), which also follows from condition 2, then recovers \(R\) from the third.

\subsection{The atomic distribution of the means}
Let \(M_3(y)=\sum_j w_j\ell_j(y)^3\). The bidegree \((0,3)\) identity from (2) gives
\[
  M_3(y)=\bigl(3y^{\mathsf T}R(y)-T(y)\bigr)/2 .
\]
The mean, variance and third moment of the discrete mean vectors are therefore \(0,V,M_3\). To recover their simplex, these data give the tensors \(J_2=\sum_j w_j u_j^{\otimes2}\) and \(J_3=\sum_j w_j u_j^{\otimes3}\) on the augmented space. For a linear functional \(f\), let \(J_3(f)\) be contraction in one position. With \(U\) the invertible matrix whose columns are \(u_j\),
\[
   J_3(f)J_2^{-1}=U\,\operatorname{diag}\bigl(f(u_j)\bigr)\,U^{-1}.
\]
Choose \(f\) with distinct values on the \(u_j\). The eigenlines recover the \(u_j\) up to permutation by normalizing the first coordinate to one. Their basis gives the weights from \(\sum w_j u_j=(1,0)\). The inverse of the covariance map recovers \(B_j(x+y)=l_j^{\mathsf T}V^{-1}[Q(x)+2P(x,y)+R(y)]\), and then \(A_j=B_j+C-\ell_j^2\). This proves the assertion.

\section{Counting planes on the cubic}

Write \(h=n-s\ge3\) and suppose \((h+1)(h+2)>6s\). Fix a subspace \(H\) of dimension \(h\). For a general cubic vanishing on \(H\), this is its only vanishing subspace of dimension at least \(h\).

To prove uniqueness, let \(H'\ne H\) have dimension \(h\), and \(r=h-\dim(H\cap H')\), with \(1\le r\le\min(s,h)\). The stratum of such \(H'\) has dimension \(r(n-r)\). Indeed, first choose the \((h-r)\)-plane \(H\cap H'\) in \(H\), then the image \(r\)-plane in the quotient \(V/H\), and finally a lift of this image modulo \(H\cap H'\). These choices have dimensions \(r(h-r)\), \(r(s-r)\) and \(r^2\). The restriction of cubics vanishing on \(H\) onto \(H'\) surjects onto the cubics vanishing on \(H\cap H'\). A linear form vanishing on the intersection in \(H'\) extends to one vanishing on \(H\), and arbitrary quadratics extend from \(H'\). Therefore the additional condition of vanishing on \(H'\) imposes
\[
 \binom{h+2}{3}-\binom{h-r+2}{3}
\]
independent linear equations. The number of equations minus \(r(n-r)\), divided by \(r\), is
\[
 \frac{3h^2-3hr+r^2+3r+2-6s}{6}
 \ \ge\ \frac{(h+1)(h+2)-6s}{6}>0.
\]
For the inequality, the numerator before subtracting \(6s\) decreases in \(r\) for \(0\le r\le h\) when \(h\ge3\), and at \(r=h\) it is \((h+1)(h+2)\). The incidence in every stratum consequently has dimension smaller than the full space of cubics vanishing on \(H\). The union of its images is contained in a proper closed subset. If a larger vanishing subspace existed it would contain an \(h\)-plane different from \(H\), so the same conclusion rules it out.

The coefficients \(Q_1,\ldots,Q_s\) of a general cubic in the ideal of \(H\) are general quadratics on \(H\). Hochster and Laksov's theorem \cite{hl} on linear syzygies of general forms implies the injectivity in condition 2 because \(sh\le\binom{h+2}{3}\). These generic conditions occur for arbitrary fixed affinely independent mean vectors and nonzero normalized weights. In fact, for any cubic \(T\) vanishing on \(H\), write \(T+2M_3=3\sum_i y_iD_i\) with \(D_i\) quadratics on the full space. The covariance choice \(A_j=C-\ell_j^2+l_j^{\mathsf T}V^{-1}D\) satisfies (1) and gives this \(T\) by (2). Over \(\mathbb C\), \(C\) is arbitrary. For fixed real positive weights and means, a common sufficiently large positive definite \(C\) makes these covariance choices positive definite. The resulting nonempty Zariski open conditions on mixture parameters hold generically in the real positive model, and the uniqueness statement there also follows by complexifying the data.

\subsection{A deterministic alternative}
A stronger pointwise hypothesis from a thick quadratic pencil also certifies uniqueness of \(H\). If every nonzero combination of the first-normal quadratics \(Q_i\) has rank greater than \(2s\), a distinct vanishing \(h\)-plane \(H'\) would supply \(x_0+y\in H'\) with \(y\ne0\). Evaluating \(T(x+x_0+y)\) on \(x\in H\cap H'\), the leading quadratic term is \(3\sum_i y_iQ_i(x)\). It must vanish on a subspace of \(H\) of codimension at most \(s\), which would give rank at most \(2s\). Thus the high-rank pencil is an explicit sufficient test for condition 1. Taking the \(Q_i\) nonsingular on disjoint blocks of dimension \(2s+1\) provides examples satisfying it and condition 2.

\section{The boundary case of recovery}

Let \(s=k-1\), \(h=n-s\ge3\). The generic-identifiability theorem through order four extends to
\[
 (h+1)(h+2)=6s.
\]
At equality, a general cubic with the prescribed mean kernel may vanish on additional \(h\)-planes. The fourth cumulant separates the correct plane from all such alternatives. We use the centered moment coordinates and reconstruction from the reconstruction theorem.

\subsection{Finitely many cubic candidates}

Fix a subspace \(H\) of dimension \(h\) and a complement \(N\) of dimension \(s\). For a distinct \(h\)-plane \(H'\), set \(r=h-\dim(H\cap H')\). The stratum dimension and cubic restriction surjectivity in the strict-threshold proof apply without change. The difference between the number of vanishing conditions and the stratum dimension is
\[
 \frac r6\bigl(3h^2-3hr+r^2+3r+2-6s\bigr).
\]
It is positive for \(r<h\), since the polynomial in \(r\) strictly decreases up to \(h\) and its value at \(h\) is zero. For \(r=h\) it is zero. Thus for generic \(T\) vanishing on \(H\) there are finitely many \(h\)-planes on which \(T\) vanishes, and every alternative \(H'\ne H\) meets \(H\) only at zero. For the last stratum, an incidence of dimension at most the base has finite fibers over a nonempty open set whenever it dominates the base, and otherwise generic fibers are empty. The complete incidence is algebraic in the Grassmannian, so zero-dimensional fibers have finitely many points. There can be no larger vanishing linear space, since every such space contains infinitely many \(h\)-planes.

\subsection{Testing the quartic on an alternative plane}

An alternative \(H'\) can come from an at-most-\(k\) representation only if it is the common kernel of exactly \(s\) independent mean deviations. A smaller span would give a larger vanishing subspace. Let \(Q'_1,\ldots,Q'_s\) be the coefficient quadratics of the first normal bidegree of \(T/3\) on \(H'\). The space they span is independent of the chosen complement and basis of normal coordinates, because \(T\) vanishes on \(H'\). The moment identity in bidegree \((4,0)\) gives the necessary membership
\[
 K|_{H'}\in \mathcal W_{H'}:=\operatorname{span}\{Q'_iQ'_j:i\le j\}.
 \tag{3a}
\]
We use this only in proving the sufficient generic recovery theorem.

At equality one has \(s>h\), since \(s-h=(h-1)(h-2)/6\). Also
\[
 \dim\mathcal W_{H'}\le\frac{s(s+1)}2<\binom{h+3}{4}.
 \tag{3b}
\]
Indeed, substituting \(s=(h+1)(h+2)/6\) makes the strict inequality equivalent to \(h(h+3)>2(s+1)\), which holds for \(h\ge3\).

Choose affinely independent centered means with covariance \(V\) on the \(s\) normal coordinates. With normalized nonzero weights, all invertible symmetric \(V\) occur over \(\mathbb C\) by changing a fixed centered simplex by a linear isomorphism. Over \(\mathbb R\), the positive simplex gives all positive-definite \(V\) in the same way. Fix \(T\) as above. For a given alternative, let \(Y\subseteq N\) be the projection of \(H'\), of dimension \(h\). Its annihilator in the dual of \(N\) is nonzero. Choose \(V\) generically so that for each of the finitely many alternatives there is an \(\eta\) in that annihilator with \(\eta^{\mathsf T}V^{-1}\eta\ne0\). This only excludes a proper algebraic condition for each alternative, since for any nonzero fixed \(\eta\) some invertible symmetric form takes a nonzero value on \(\eta\).

Write \(y\) for the normal coordinates on the full space and \(D=\sum_j w_j l_jB_j\) for the vector of quadratics from the true means. It ranges over the affine fiber
\[
 3y^{\mathsf T}D=T+2M_3,\qquad K=3D^{\mathsf T}V^{-1}D-2M_4 ,
\tag{3c}
\]
where the mean moments \(M_a=\sum_j w_j\ell_j^a\) are fixed. This parametrization follows from the same covariance reconstruction as in the reconstruction theorem and allows any such \(D\). For a normal coefficient vector \(\xi\) and a linear form \(L\) on the full input space, change \(D\) by \(zE\), where
\[
 E=\eta(\xi^{\mathsf T}y)L-\xi(\eta^{\mathsf T}y)L .
\]
Here \(z\) is a scalar parameter. The dot product \(y^{\mathsf T}E\) vanishes, so the cubic remains fixed. On \(H'\), the change becomes \(z\eta(\xi^{\mathsf T}y)L\), because \(\eta\) annihilates \(Y\). The coefficient of \(z^2\) in the restricted fourth cumulant is
\[
 3(\eta^{\mathsf T}V^{-1}\eta)\,((\xi^{\mathsf T}y)|_{H'})^2(L|_{H'})^2 .
\]
The restrictions of the normal linear forms span the dual of \(H'\), since its projection to \(N\) is injective. The displayed quartics span all quartics on \(H'\) as \(\xi,L\) vary. They include nonzero multiples of every fourth power of a linear form, and such fourth powers span in characteristic zero. Equation (3b) then ensures that for each alternative the membership (3a) is a proper algebraic condition on the affine fiber of \(D\) in (3c). A generic \(D\) excludes all alternatives simultaneously.

The genericity assertion can be made over the complex parameters. The good cubic locus contains a nonempty Zariski open, with the above finite alternative fibers. For each such cubic, the excluded covariance and quartic-fiber conditions lie in proper algebraic subsets of their respective parameter spaces. The set of excluded parameters is constructible because the auxiliary planes lie in a Grassmannian, and (3a) is equality of two matrix ranks. Applying the fiber dimension bound before projecting these incidences shows that the closure of the bad locus has smaller dimension than the full parameter space. The positive real mixtures form a nonempty Euclidean open subset of real parameters and are Zariski dense in the complex parametrization, so the same generic conclusion holds there.

Finally Hochster–Laksov gives independence of the linear multiples of the \(Q_i\) on the true \(H\), since \(sh=\binom{h+2}{3}\) at equality. The reconstruction on the uniquely surviving plane proceeds as in the strict-threshold proof and identifies the weights, means and covariances up to permutation. A representation with fewer components would have a larger vanishing plane, already ruled out.
This proves Theorem \ref{main}, part 3.

\section{The differential of the reconstruction}
\subsection{Linear multiples of general quadrics}\label{linmult}
Here is a direct incidence proof of the case of \cite{hl} used above, with a bound on the exceptional set. Take $s$ quadrics $Q_i$ on an $h$-space, $h\ge3$, and let
\[
 \mathcal L_Q:(H^*)^s\longrightarrow\operatorname{Sym}^3 H^*,
       \qquad L\longmapsto\sum_i L_iQ_i .
\]
Consider the locus where this map has a nonzero kernel. A rank $r$ tuple of linear forms means that its entries span an $r$-space in $H^*$. Such tuples, up to simultaneous scaling, vary in dimension
\[
 r(h-r)+sr-1 .
\]
Indeed one first chooses the span and then an ordered spanning list. Fix such a tuple $L$. As the quadrics vary, $\sum_iL_iQ_i$ ranges over the degree-three part of the ideal of that span. In a basis adapted to it, the missing monomials are precisely those using only the remaining $h-r$ coordinates. Thus vanishing imposes
\[
       c_r=\binom{h+2}3-\binom{h-r+2}3
\]
conditions. Projecting the incidence to $Q$ proves that the bad locus has codimension at least
\[
       1+\min_{1\le r\le\min(h,s)}
                \{c_r-r(h+s-r)\}.
\]
The same polynomial in $r$ as in the plane count appears. Its value inside braces is nonnegative when $(h+1)(h+2)\ge6s$. This yields injectivity for general $Q$. At equality the map is square. Its determinant is a nonzero homogeneous polynomial of positive degree, so the exceptional set then has codimension exactly one over $\C$.

The difference of one dimension between this argument and the plane count has a geometric explanation. A nonzero infinitesimal motion of a plane can be scaled without affecting tangency. A second actual plane cannot be identified with its scalar multiples in a graph chart. Consequently the square case still gives infinitesimal isolation even though the global count can permit other planes.

\subsection{Linearizing the plane equation}
Fix a decomposition of input space as $H\oplus N$. Planes transverse to $N$ are graphs of $L:H\to N$. In these coordinates define
\[
   \Phi(T,L)(x)=T(x+Lx)/3 .
\]
If $\Phi(T,0)=0$, then
\[
        \partial_L\Phi(T,0)[M]=\sum_i Q_i(x)(Mx)_i .
\]
Indeed the terms of normal degree two and three disappear after differentiation at zero. The injectivity criterion used to solve for the mixed covariance terms in (3) is therefore exactly the vanishing of the tangent space to the scheme of $h$-planes in the cubic at the given plane.

\begin{prop}\label{local}
Suppose $s+1$ components have affinely independent means and nonzero normalized weights, and $\mathcal L_Q$ is injective at the true plane. Locally, after choosing an order of the components, the moment map through degree four admits an analytic left inverse on a neighbourhood of the given moment vector. In particular its differential is injective at the parameter point.
\end{prop}
\begin{proof}
Choose $sh$ cubic coefficients whose Jacobian with respect to the entries of $L$ is nonsingular. Impose those $sh$ coefficient equations in $\Phi=0$. The analytic implicit function theorem gives a unique nearby graph for every nearby cubic using these selected equations. For data coming from nearby parameters the true common kernel is nearby, since an invertible mean minor remains invertible. This kernel satisfies the selected equations, so it is the graph found.

Transport the splitting to the new graph using the shear $x+y\mapsto x+Lx+y$. This varies analytically. The three linear systems in (3) have injective coefficient maps at the base point. For each system select a full set of independent rows there. Their determinants remain nonzero locally, so the solutions from those rows depend analytically on all the input coefficients. Inverting $V^{-1}$ is valid on a possibly smaller neighbourhood.

Choose one contraction separating the augmented means at the base point. Simple roots of the characteristic polynomial depend analytically on the entries in a neighbourhood after labeling them. For each root the eigenvector can be normalized at its first entry by solving a nonsingular subsystem. This follows because the kernel is a line and its first coordinate is nonzero there. The augmented vectors still form a basis, so solving for the weights and applying the remaining formulas are analytic operations. Moving back by the inverse shear and restoring the mean completes the construction.

For arbitrary perturbed data this algorithm need not realize the unselected equations. For data generated from nearby parameters it returns those parameters with the chosen local labeling. Differentiating the resulting identity yields an injective differential.
\end{proof}

The assertion holds even if the cubic has other isolated planes far from the chosen one. It does not depend on a global selection rule for those planes. In particular, the quartic test at equality solves a global problem absent in this local calculation.

\subsection{An explicit estimate for locating the plane}
Use Euclidean coefficient norms in fixed bases and the Frobenius norm on $L$. Expand the cubic as
\[
 \Phi(T,L)=\mathcal L_Q L + U(L,L)+W(L,L,L)
\]
at a solution with $L=0$, using polarization in $L$. Let $\sigma>0$ be the least singular value of $\mathcal L_Q$ and take operator norms of the multilinear maps. For any radius $r$ satisfying
\[
       r\|U\|+r^2\|W\|\le\sigma/2
\]
and any $\|L\|\le r$ we have
\[
       \|\Phi(T,L)\|\ge(\sigma/2)\|L\|.
\]
Let $b_r$ be the maximum operator norm of $D\mapsto\Phi(D,L)$ over this ball, finite by compactness. If a perturbed cubic $\widetilde T$ has a graph in the ball with residual at most $\delta$, then
\[
 \|L\|\le\frac{2}{\sigma}
       \bigl(\delta+b_r\|\widetilde T-T\|\bigr).
\]
This follows by adding and subtracting the perturbed restriction. The expression uses all coefficients of the restriction and applies to approximate solutions. It explicitly displays the loss as the quadrics approach a linear syzygy.

For the remaining parameters, Proposition \ref{local} implies a local Lipschitz bound by bounding the derivative on a smaller closed ball. Uniform bounds across the entire identifiable locus would require more. For example, let a weight tend to zero while holding the means and covariances bounded. The derivative of the observed moments in a unit covariance direction of that component is proportional to its weight. Even if every positive point in the path is locally identifiable, the norms of left inverses must diverge. Such a path can be arranged with two components by keeping a nonzero difference of the conditional covariance forms on their common mean kernel. Its first-normal quadratic is then a nonzero multiple of that difference at every interior weight.
\section{A finite reconstruction procedure}
The recovery argument gives a test for specific exact data whenever a finite set of candidate planes is available. We specify its promise and output to distinguish uniqueness from consistency.

\begin{prop}\label{algorithm}
Suppose $h=n-s\ge1$, $s\ge1$, and the cubic has a nonempty finite set of vanishing $h$-planes over $\C$. For each plane form its first-normal quadrics and discard the plane if the quartic restriction fails (3a). Suppose $\mathcal L_Q$ is injective for every remaining plane. Then the following procedure returns all complex representations of length at most $s+1$, up to permutations, and hence decides whether the list is empty. It returns at most one representation per remaining plane.
\end{prop}
\begin{proof}
The common kernel of any such representation contains an $h$-plane. A larger kernel would contain a positive-dimensional family of them, contradicting finiteness. Thus the means form an affine simplex and all necessary equations already derived apply. Each true plane passes (3a).

For each survivor solve the first identity of (3) as a linear system for a symmetric matrix $W$. Reject if inconsistent or if $W$ is singular. Put $V=W^{-1}$. Solve the second identity for the bilinear $P$, then the third for the quadratic $R$, rejecting any inconsistency. Compute $M_3$ from the cubic and form the augmented second and third moment arrays. In entries with one or more indices in the constant coordinate, fill the third array with the known lower moments. The second array is block diagonal with blocks $1,V$.

For the contraction choose trial linear functionals on augmented coordinates
\[
          f_t(u)=u_0+\sum_{i=1}^s t^i u_i .
\]
For each distinct pair of normalized augmented vectors, equality of their trial values holds at at most $s$ distinct scalars because the difference is a nonzero polynomial of degree at most $s$. Hence among
\[
                 1+s\binom{s+1}2
\]
distinct integer trials at least one separates every pair of a true candidate. For each trial detect simple spectrum by the characteristic polynomial and its derivative. If none has simple spectrum, discard the candidate.

Use the first simple spectrum to normalize the eigenlines, and reject if any line has first coordinate zero. Recover the weights by the augmented basis equation, rejecting zero weights. Recover $B_j$ and the covariance forms as above. Finally recompute all four data tensors, including the original mean, and reject any disagreement. This last test includes the unexamined bidegrees of the quartic and checks that the formal third array indeed comes from the reconstructed simplex. On true data each operation was forced. Every surviving output is therefore valid, and none has been lost.
\end{proof}

The procedure does not require a generic trial selected by randomness. For algebraic input the finite plane list itself can be obtained by covering the Grassmannian with the finitely many pivot charts. In each chart expand $T$ after substituting the graph. The equations on the entries have a finite zero set. For a nonempty set the corresponding quotient algebra is finite dimensional. To see this, for each coordinate take the monic polynomial having all its distinct values on the finite set as roots. A power belongs to the equation ideal by the Nullstellensatz. Reducing by these univariate polynomials bounds the exponents in a spanning list. One can compute the quotient by a Gr\"obner basis, list eigenvalues of multiplication by each coordinate, and test the Cartesian product of the lists in the equations. Evaluation at a point is a common left eigenvector, so the process cannot omit a solution. A unit ideal gives no solutions. Duplicate planes across charts are identified by their row spaces. This is a finite algebraic procedure without an efficiency claim.

For real data one may filter the complex outputs for realness, positive weights and positive-definite covariance matrices. A plane that is not fixed under conjugation cannot occur as the kernel of a list of real means. The finite-plane hypothesis concerns the complex problem even if only real representations are sought.

\subsection{Why the last consistency test matters}
Consider $s=1$, write the transverse coordinate as $y$, and let $q$ be a nonsingular quadratic in $h\ge3$ kernel variables. Give the two components equal weights, means $\pm y$ and conditional centered second moments $B_1=q$, $B_2=-q$. Take a sufficiently large common $C$ so that $C\pm q-y^2$ are positive definite. Then
\[
      T=3yq,\qquad K=3q^2-2y^4.
\]
The only vanishing hyperplane is $y=0$ since $q$ has no linear factor even over $\C$. The first-normal quadratic $q$ has no nonzero linear annihilator. Now prescribe the same $C,T$ but $K'=3q^2-y^4$. The plane test passes, and all three linear systems in (3) give exactly the previous solutions. Even the augmented simplex reconstruction succeeds. But the predicted pure $y^4$ term is $-2y^4$, so no representation of length at most two exists. This example separates a necessary plane membership test from an actual decision procedure.

\subsection{An explicit simplex in arbitrary dimension}
Take $s$ disjoint blocks of $2s+1$ variables each in $H$ and normal coordinates $y_1,\ldots,y_s$. Write $q_i$ for the sum of squares in block $i$. Use equal weights and means $y_1,\ldots,y_s,-\sum_i y_i$. Choose
\[
 B_{s+1}=-\sum_i q_i,\qquad
 B_i=(s+1)q_i-\sum_jq_j\quad(1\le i\le s).
\]
Then the first-normal quadrics are exactly $q_i$. Indeed the difference $B_i-B_{s+1}$ equals $(s+1)q_i$, so that $\sum_j w_j\ell_j B_j=\sum_i y_iq_i$. Any nonzero linear combination of the $q_i$ has rank at least $2s+1$, and hence the common kernel is unique by the deterministic rank test.

For injectivity, in a relation $\sum_i q_iL_i=0$ first set every block except $i$ to zero. This forces the part of $L_i$ internal to block $i$ to vanish. For each pair of distinct blocks $i,j$, compare the terms of degree two in block $i$ and degree one in block $j$. These give $q_i$ times the block $j$ part of $L_i$, so that part also vanishes. Thus the pointwise test holds. Choosing $C=(2s+2)I$ makes all $A_j=C+B_j-\ell_j^2$ positive definite, since each $B_j$ is bounded below by $-I$ and each squared mean above by $sI$.

The family also permits a direct check of the first recovery system. Put $J=\one\one^{\mathsf T}$ in $s$ dimensions. Then
\[
 V=\frac{I+J}{s+1},\qquad
 V^{-1}=(s+1)I-J.
\]
Restriction to $H$ gives
\[
 K|_H=3\left((s+1)\sum_iq_i^2-
                          \left(\sum_iq_i\right)^2\right).
\]
The off-diagonal entries of $V^{-1}$ are negative for $s\ge2$ even though the weights, covariances and $q_i$ are positive on their respective spaces. Requiring nonnegative matrix entries in the first linear system would therefore lose valid positive data.

\section{Length and singular loci}
Before treating exact lengths it is useful to record a bound that applies to data with arbitrary cubic. For a subspace $H$ on which $T$ vanishes let $e(H)$ be the dimension of the span of the restrictions $dT(x)[y]$ as quadrics in $x\in H$ when $y$ varies over the ambient space. Let $c(H)$ denote the codimension in the complexification of $H$ of the affine critical locus of $K|_H$. Over $\C$ no change of field is needed. For an identically zero restriction put $c(H)=0$.

\begin{prop}
If a representation of length $k$ has common mean kernel $H$ of codimension $t$, then
\[
       e(H)\le t,\qquad
       k\ge 1+t+\max(0,c(H)-e(H)).
\]
\end{prop}
\begin{proof}
The derivative vanishes for tangent directions, giving the first bound. In component space put $b(x)=(B_j(x))_j$ for $x\in H$ and let $D$ be the span of these vectors. The coordinate coefficients of $b$ span the same space because linear functionals annihilating all evaluations annihilate the polynomial. By centering, $D\subseteq\one^\perp$.

Choose directions $y_i$ so that the $t$ vectors $(\ell_j(y_i))_j$ form a basis for all evaluations of the means. These vectors are orthogonal to $\one$, which has square one. Consequently the $t$ functionals on $\one^\perp$ obtained by pairing with them are independent by nondegeneracy of that restricted form. Their common kernel in $\one^\perp$ has dimension $k-1-t$. On $D$ the same list of functionals has rank $e(H)$, by differentiating (2). Hence
\[
           \dim D\le k-1-t+e(H).
\]
The vanishing set of $b$ in $H$ is cut out by $\dim D$ quadrics and contains the origin. At each such point the differential of $3\br b b$ vanishes. This is the restricted quartic by (2), so $c(H)\le\dim D$ by the affine dimension bound. Combining with $t\le k-1$ proves the result.
\end{proof}

The bound is effective when the normal derivatives span few quadrics. In the simplex regime with independent $Q_i$ one has $e(H)=t$, and the argument gives no additional contribution from missing normal derivatives. At the other extreme $T=0$ every normal derivative vanishes. This is where disjoint blocks of nonsingular quadrics provide exact examples. The next construction also ensures that the positive realization reaches minimum length even for arbitrarily small prescribed positive covariance.

\section{Exact length with zero third moment}

Let \(V=\bigoplus_{i=1}^r V_i\) with \(r\ge1\), \(\dim V_i\ge3r\), and let \(q_i\) be a nonsingular quadratic form on \(V_i\), extended to depend on that block alone. Let \(G\) be a nonsingular quadratic form in \(r\) variables. Over \(\mathbb C\), for arbitrary \(\mu,C\) the prescription
\[
 T=0,\qquad K=G(q_1,\ldots,q_r)
\tag{4}
\]
has minimum length \(r+1\). Every minimal representation has all its means equal to \(\mu\). Over \(\mathbb R\) the same result holds with \(G(z)=\sum_i z_i^2\), each \(q_i\) positive definite on its block, arbitrary real \(\mu\), and \(C\succ0\), using positive weights and positive-definite component covariances.

For the lower bound, suppose a representation uses \(k\le r+1\) components. Let \(t\) be the dimension spanned by its mean deviations and \(H\) their common kernel, so \(t\le k-1\le r\). Evaluating the derivative of \(T=0\) at \(x\in H\) in an arbitrary direction \(y\) gives, by (2),
\[
 \sum_j w_j\ell_j(y) B_j(x)=0.
\]
Together with the mean-zero relation \(\sum_j w_jB_j|_H=0\), these are \(t+1\) independent linear relations on the list of quadratic forms \(B_j|_H\). Their coefficient vectors have rank \(t+1\). The vectors \((w_j\ell_j(y))_j\) span dimension \(t\) and have coordinate sum zero, and \((w_j)_j\) has coordinate sum one. The span of the restricted quadratics has dimension at most \(k-1-t\). On their common zero locus the gradient of \(K|_H=3\sum_j w_j(B_j|_H)^2\) vanishes. The affine dimension theorem puts the codimension of this singular locus at most \(k-1-t\).

The singular locus of the form in (4) restricted to \(H\) has codimension at least \(r\). To see this, first consider its subset with all \(q_i=0\). For each \(i\), the subspace \(V_i\cap H\) has codimension at most \(t\) in \(V_i\). The restriction of \(q_i\) to it is nonzero because a totally isotropic subspace of a nonsingular symmetric form has dimension at most half the ambient dimension. Fixing a complementary coordinate to \(\bigoplus_i(V_i\cap H)\) in \(H\), the equations \(q_i=0\) are separately nonconstant quadratics in disjoint blocks. Every fiber of the simultaneous zero set loses at least \(r\) dimensions. At any other singular point of \(K|_H\), some \(\partial_iG(q_1,\ldots,q_r)\ne0\). Testing the derivative of \(K|_H\) on \(V_i\cap H\) forces the \(i\)-th component of that point into the \(q_i\)-orthogonal complement of \(V_i\cap H\), of dimension at most \(t\). The projection of \(H\) to \(V_i\) has dimension at least \(\dim V_i-t\). Thus each such locus has codimension at least \(\dim V_i-2t\ge r\) in \(H\). This proves the required codimension bound over \(\mathbb C\) and hence also the lower bound for real representations by complexification. It gives \(k\ge r+t+1\).

\subsection{Representations at the lower bound}
For the complex upper bound, diagonalize \(G\) to write \(K=\sum_{i=1}^r q_i'^2\) with \(q_i'\) linear combinations of the original forms. In \(\mathbb R^{r+1}\) choose \(r\) orthonormal columns spanning the coordinate-sum-zero subspace, and let \(a_{ji}\) be their entries multiplied by \(\sqrt{(r+1)/3}\). Use all means equal to \(\mu\), weight \(1/(r+1)\) for each, and covariance \(A_j=C+\sum_i a_{ji}q_i'\). Equation (2) gives \(K\) and (1) gives \(C\).

For the positive real upper bound, take \(0<w<1/r\) and a random vector \(U\) in \(\mathbb R^r\) equal to each coordinate basis vector with probability \(w\) and zero with probability \(1-rw\). Let \(J\) be the all-ones \(r\times r\) matrix and \(\gamma=(1-rw)^{-1/2}\). Set
\[
 Z=\frac{I+(\gamma-1)J/r}{\sqrt{3w}}\,
      (U-w\boldsymbol 1).
\]
Its mean is zero and its covariance is \(I/3\), by diagonalizing \(wI-w^2J\) on the all-ones direction and its orthogonal complement. The value when \(U=0\) is \(-\gamma\sqrt{w/3}\,\boldsymbol1\). The other values add an entrywise nonnegative column of the multiplier. Thus the \(r+1\) conditional covariance forms \(C+\sum_i Z_iq_i\) are all positive definite once \(w\) is small enough. The baseline \(C-\gamma\sqrt{w/3}\sum_i q_i\) tends to \(C\), and all increments are positive semidefinite. Their weighted mean is \(C\) and (2) gives \(K=\sum_i q_i^2\) with identical means.

\section{All minimum representations for the block family}
The proof of the length bound also determines a space of quadrics that can be read off from the quartic alone. Here we classify the residual ambiguity. We retain the hypotheses on the block dimensions in (4), including for $r=1$. Write $G(z)=z^{\mathsf T}Mz$ with $M$ invertible and symmetric.
\begin{thm}\label{allblocks}
In every minimum representation of (4) one has
\[
         A_j=C+\sum_{i=1}^r d_{ji}q_i .
\]
For a prescribed list of $r+1$ nonzero weights summing to one, all such representations are parametrized by matrices $D=(d_{ji})$ satisfying
\[
       w^{\mathsf T}D=0,\qquad
       3D^{\mathsf T}\operatorname{diag}(w)D=M.
\]
The means are equal to $\mu$. Over the reals with positive weights the additional condition is strict positivity of each displayed covariance. The space spanned by the $q_i$ is intrinsic to $K$.
\end{thm}
\begin{proof}
Work first over $\C$. Put $Z=\{q_1=\cdots=q_r=0\}$ in the full input space of dimension $n$. It is irreducible of dimension $n-r$. Indeed each block cone is irreducible since its form has rank at least three and a product of two linear forms has rank at most two. The direct product of these cones over $\C$ is irreducible. Every point of $Z$ is critical for $K$.

At any other critical point, $Mq$ has a nonzero entry, say the $i$th. Differentiation along block $i$ then forces the entire vector in this block to vanish by nonsingularity of $q_i$. The union of these coordinate subspaces has dimension at most $n-3r$. Consequently $Z$ is the unique component of the critical locus of dimension at least $n-r$. This identifies $Z$ from $K$.

The preceding length argument forces all means in a minimum representation to coincide. The common zero set of its $B_j=A_j-C$ is contained in the critical locus, since $K=3\sum_jw_j B_j^2$. The weighted relation among these quadrics gives at most $r$ equations. Thus the common zero set has a component of dimension at least $n-r$, which must equal $Z$. In particular every $B_j$ vanishes on $Z$.

We claim that all quadratic forms vanishing on $Z$ are in the linear span of the block forms. To check this, restrict such a form to a single block with the others set to zero. It vanishes on the irreducible cone there, so it is a scalar multiple of $q_i$ by the Nullstellensatz and squarefreeness. Subtract these multiples. For two blocks the remaining mixed term is bilinear and vanishes on every pair of null vectors of the two forms. The null vectors in each block span it. Otherwise a nonzero linear form would vanish on the cone and would be divisible by the irreducible quadratic. The bilinear term is therefore zero by expanding in spanning vectors. This proves the claim and identifies the space of quadrics intrinsically.

Now substitute the expansion of $B_j$ into the two equations for the average and the sum of squares. All $q_i$ are independent, and so are their pairwise products with unordered indices. For the latter assertion we can prescribe arbitrary values of all the $q_i$ independently over $\C$ by scaling one vector in each block. The matrix identities follow. Conversely the two matrix identities imply all the moment equations because the means coincide. For real data with real block forms the expansion coefficients are real by uniqueness and conjugation. Positive definiteness and positive weights are precisely the remaining requirements.
\end{proof}

\subsection{What fixed weights determine}
In the positive construction with $M=I$, fix a weight vector $w$ in the interior of the probability simplex. Let $W=\operatorname{diag}(w)$ and write $a=(\sqrt{w_j})_j$. The matrix
\[
              U=\sqrt3 W^{1/2}D
\]
must have orthonormal columns spanning the hyperplane $a^\perp$. Thus all candidates at these weights differ by right multiplication by an orthogonal matrix in dimension $r$. The condition that all $A_j$ be positive definite is open inside this group. For any choice of weights admitting one strictly positive representation and $r\ge2$, this gives a continuum of distinct unordered minimum representations. Indeed the action on full column rank matrices is free and quotienting by a finite group cannot make a positive-dimensional family finite.

A useful formula follows by computing the projector onto $a^\perp$. From $UU^{\mathsf T}=I-aa^{\mathsf T}$ we obtain for the row vectors $d_j$ of $D$
\[
     3d_j\cdot d_l=
        \begin{cases}
          1/w_j-1 & j=l,\\
          -1 & j\ne l .
        \end{cases}
\]
In particular their lengths determine the weights. Even when the weights are unknown, specifying the conditional covariances determines them on this family. The representation remains nonunique because the moments themselves do not specify the conditional covariances.

For the complex version, choose one matrix $D_0$ solving the equations for fixed weights. Such a matrix exists because the weighted pairing on $\one^\perp$ is nondegenerate and every two nonsingular symmetric forms of dimension $r$ are congruent over $\C$. The columns give a basis of that hyperplane. Every other solution has the form $D_0R$ with
\[
                     R^{\mathsf T}MR=M .
\]
Thus for fixed weights the parameter space is a copy of the orthogonal group of the form $M$. When $r=1$ there are two labeled solutions, which can coincide modulo permutation for equal weights. The distinct-means hypothesis in the reflection argument prevents exactly this type of collapse.

\subsection{A sharp restriction on balanced representations}
Take the positive version with $q_i$ the usual squared norms in their blocks and $C=cI$. For a candidate $D$, positivity is equivalent to
\[
                        d_{ji}>-c\quad\text{for all }j,i.
\]
Suppose first that all weights are equal. Every column has sum zero and squared norm $(r+1)/3$. If $d$ is such a column, the entries of $d+c\one$ are strictly positive, so
\begin{align*}
 (r+1)/3+(r+1)c^2
       &=\|d+c\one\|^2\\
       &<\left(\sum_j(d_j+c)\right)^2
        =(r+1)^2c^2 .
\end{align*}
Hence $c>1/\sqrt{3r}$ is necessary. In particular, minimum length can be attainable for every positive $c$ while uniform weights are impossible for an entire interval of covariances. For $r=1$ this threshold is exact, as the column is $(1,-1)^{\mathsf T}/\sqrt3$ up to sign. For larger $r$ the individual column constraint need not capture simultaneous orthogonality.

More generally, let $w_*$ denote the smallest weight. For any column put $z_j=d_j+c>0$. The weighted mean is $c$ and the weighted second moment is $c^2+1/3$. It follows that
\[
 c^2+1/3=\sum_j w_jz_j^2
  \le w_*^{-1}\sum_j(w_jz_j)^2
  < w_*^{-1}c^2 .
\]
Therefore $w_*<3c^2/(1+3c^2)$. This bound has the correct order as $c$ decreases to zero. In the positive construction above with $r$ rare atoms choose $w=c^2$ for all sufficiently small $c$. The baseline coefficient in each block becomes
\[
          c-\frac{c}{\sqrt{3(1-rc^2)}} ,
\]
which is positive when $rc^2<2/3$. The remaining increments are nonnegative. For small $c$ the last weight $1-rc^2$ exceeds $c^2$, so $w_*=c^2$. The necessity of a small weight here follows solely from the prescribed second and fourth moments and the proved minimum length.

\section{An exact real test for two components}

For this section whiten \(C\succ0\) to the identity \(I\). A unit linear form \(v\) is measured in the whitened coordinates.

If \(T\ne0\) and is not a pure cube, list its real linear factors up to scale and choose a unit representative \(v\) for each. If there are none, length at most two is impossible. For each \(v\), set \(Q=T/v\). Test whether
\[
 K=aQ^2+bv^2Q+cv^4,\qquad
 a>0,\qquad c=-\frac{b^2}{8a}-\frac{2}{9a^2}.
 \tag{5}
\]
Since \(Q\) is not proportional to \(v^2\), these three coefficients are unique when they exist. Indeed, dividing a putative relation by \(v^4\) would make the nonconstant rational function \(Q/v^2\) algebraic over the constant field. Define
\[
 t=\sqrt{9b^2/16+4/(3a)},\qquad h=3b/(4t),\]
\[
 \alpha=(1-h)/2,\qquad\beta=(1+h)/2,\qquad p=\alpha\beta ,
\]
\[
 D=\frac{Q/(pt)-h t^2 v^2}{3},\qquad
 A_1=I-pt^2v^2+\beta D,\qquad A_2=I-pt^2v^2-\alpha D .
 \tag{6}
\]
The exact test is that some factor passes (5) and both \(A_1,A_2\) in (6) are positive definite. In that case the representation is unique up to exchanging the components, with weights \(\alpha,\beta\) and centered means \(\beta tv,-\alpha tv\).

\subsection{Deriving the coefficients}
To prove this, in any two-component representation write the two centered means as \(\beta L,-\alpha L\), their covariance difference as \(D\), and \(h=\beta-\alpha\). Then direct use of the Gaussian moments gives
\[
 T=pL(hL^2+3D),\qquad
 K=p\bigl[(1-6p)L^4+6hL^2D+3D^2\bigr].
 \tag{7}
\]
In fact the raw average covariance is \(\bar A=\alpha A_1+\beta A_2=I-pL^2\), and the mixture fourth moment before subtracting \(3I^2\) is \(p(1-3p)L^4+6pL^2(\bar A+hD)+3(\bar A^2+pD^2)\). Since \(T\ne0\), \(L=t v\) for some factor and \(t>0\) after ordering the components. Substituting the first equation of (7) into the second gives
\[
 a=\frac1{3pt^2},\quad b=\frac{4ht}{3},\quad
 c=-\frac23p(1-p)t^4 .
\]
Using \(h^2=1-4p\) eliminates \(p,h,t\) and gives exactly (5) and the reconstruction (6). Conversely, (5) ensures that (6) yields nonzero positive weights and satisfies (7), and positive definiteness gives the required mixture.

Two distinct projective factors cannot pass. In the formula for the first factor \(v\), the quadratic \(Q\) is divisible by the second factor \(v'\). Restriction to \(v'=0\) makes \(K=cv^4\), strictly negative wherever \(v\ne0\). In the formula for \(v'\), the same restriction makes \(K=a'(T/v')^2\ge0\). Thus the factor is unique. Reversing the sign of its representative exchanges the two components.

\subsection{The cube and zero cases}
If \(T=qv^3\) with unit \(v\) and \(q\ne0\), length at most two holds exactly when \(K=\kappa v^4\) and \(\kappa>q^2-2\). Equation (7) forces the pure fourth power. The moment inequality in the \(v\) direction follows by taking the expectation of \((X^2-qX-1)^2\) under mean zero and variance one. For a positive-variance Gaussian mixture its expectation is strictly positive, yielding \(3+\kappa>q^2+1\). Conversely, choose the unique \(r\in(0,1)\) with \(q^2/r-2r^2=\kappa\). A centered two-point distribution with variance \(r\) and third moment \(q\) has fourth moment \(r^2+q^2/r\). Explicitly take \(t=\sqrt{4r+(q/r)^2}\), \(h=q/(rt)\) and weights and means \(\alpha,\beta,\beta t,-\alpha t\) as above. With these means along \(v\) and common covariance \(I-rv^2\), the two-component Gaussian mixture has the required moments.

If \(T=0\), length at most two holds precisely in one of the following cases.

\begin{itemize}\item \(K=3Z^2\) for a real quadratic \(Z\) whose positive extreme eigenvalue and magnitude of the negative extreme eigenvalue, each truncated below at zero, have product less than one. This includes \(K=0\).
\item \(K=-\kappa v^4\) for a unit \(v\) and \(0<\kappa<2\).\end{itemize}

For identical means, (7) gives \(K=3pD^2=3Z^2\), where \(Z=\sqrt pD\). With \(r=\sqrt{\beta/\alpha}>0\), the two covariance forms are \(I+rZ\) and \(I-Z/r\). A positive \(r\) making both positive definite exists exactly under the eigenvalue condition. For distinct means, \(T=0\) in (7) forces \(D=-hL^2/3\) and \(K=-2p(1-p)L^4/3\). The strict fourth-moment inequality above gives \(\kappa<2\), using \(q=0\). Conversely, choose equal weights, means \(\pm\sqrt{u}\,v\) and covariance \(I-uv^2\), with \(u=\sqrt{\kappa/2}\in(0,1)\). This gives \(K=-2u^2v^4\) as required. A single component occurs exactly for \(T=K=0\).

\section{Real length with only the cubic prescribed}
The preceding test uses the whole fourth cumulant. We next allow it to vary. This changes both the dimension of the admissible family and the role of strict inequalities. Denote by $m(C,T)$ the least number of positive components with given covariance $C\succ0$ and central third moment $T$. The mean is arbitrary, by translation. Let $s$ now denote the real slice rank of $T$, namely the least number of terms in a representation
\[
       T=\sum_{i=1}^s u_iD_i
\]
with real linear forms $u_i$ and quadratic forms $D_i$. Equivalently it is the least codimension of a real linear subspace on which $T$ vanishes. Indeed, if the subspace has transverse coordinates $y_i$, each surviving monomial contains at least one $y_i$. Grouping by a choice of such a factor proves the converse to the immediate vanishing implication.

\begin{thm}[Amplitude threshold]\label{amp}
If $T\ne0$, there is $\lambda_*(C,T)\in(0,\infty]$ with
\[
 m(C,\lambda T)=
 \begin{cases}
 s+1&0<\lambda<\lambda_*,\\
 s+2&\lambda_*\le\lambda<\infty .
 \end{cases}
\]
If $s=1$, this threshold is infinite exactly when the real zero set of $T$ is a hyperplane.
\end{thm}

\subsection{A construction with one extra component}
We first give a direct proof of the bounds of Graham \cite[Theorem 3]{g3}. Any $k$-component representation has a plane of vanishing of codimension at most $k-1$, by (2). This gives $k\ge s+1$. Conversely, choose a minimal representation $T=\sum u_iD_i$. The $u_i$ are independent, since any dependence would combine terms. Give $s+1$ equally weighted components centered means $u_1,\ldots,u_s,-\sum u_i$.

For clarity we describe the unrestricted covariance construction without any choice of complement. Let $\ell_j$ be these means and let $M_3$ be their discrete third moment. Write
\[
    (T+2M_3)/3=\sum_{i=1}^s u_iE_i
\]
by collecting monomials in the ideal of the $u_i$. Take $B_{s+1}=-\sum_i E_i$ and $B_i=B_{s+1}+(s+1)E_i$ for the first $s$ components. The sum of the $B_j$ is zero and the average of $\ell_j B_j$ equals $\sum u_i E_i$. Hence $A_j=C_0+B_j-\ell_j^2$ realizes $(C_0,T)$ algebraically with any desired $C_0$. Choosing $C_0$ to be a sufficiently large multiple of the identity makes all these matrices positive definite.

There is a way to restore the desired covariance $C$ while keeping $T$ exactly. Multiply the random vector in this auxiliary mixture by $L>1$, give the resulting mixture total weight $L^{-3}$, and add a zero-mean Gaussian of weight $1-L^{-3}$ and covariance
\[
    A_*=\frac{C-L^{-1}C_0}{1-L^{-3}} .
\]
For large $L$ the numerator is positive definite. Both subpopulations have mean zero. Their contribution to the covariance is $L^{-1}C_0+(1-L^{-3})A_*=C$. Their contribution to the third moment is $L^{-3}L^3T=T$. Thus $s+2$ components suffice. For $T=0$ a single Gaussian suffices.

\subsection{Why the endpoint is excluded}
To keep exactly $s+1$ components, begin with the unrestricted realization at $C_0=C$, possibly with indefinite conditional matrices. For $a>0$ use
\[
       \ell'_j=a\ell_j,\qquad
       A'_j=(1-a^2)C+a^2 A_j .
\]
The average second moment remains $C$. In the cubic expression $\sum_j w_j(\ell_j^3+3\ell_j A_j)$, the term from the common added covariance vanishes by centering. The result is $a^3T$. For sufficiently small $a$ all conditional covariances are positive. If they were positive already, positivity persists for every $0<a\le1$ and for $a$ slightly above one. Hence the admissible set of positive amplitudes for length $s+1$ is nonempty, downward closed and open. This proves the first assertion of Theorem \ref{amp}.

The change also sends $B_j$ to $a^2B_j$ and $K$ to $a^4K$. Thus when both moments are being prescribed, a positive realization produces an entire curve $(a^3T,a^4K)$ for $0<a\le1$. The construction with a rare extra component has different behaviour. Its fourth raw moment contains the term $L$ times the auxiliary fourth raw moment, which grows in every nonzero direction. That construction cannot be used to preserve an arbitrary fixed fourth cumulant.

\subsection{Keeping a chosen linear factor}
For $s=1$ write $T=vQ$ with $v$ a real linear form. There are at most three choices up to scaling. Fix $v$, with no unit normalization required. To test the same direction for $\lambda T$ use the following pair of matrices with $X,Y>0$:
\begin{align*}
 P_1&=XC+\lambda Q-\frac{XY(2X+Y)}{27}v^2,\\
 P_2&=YC-\lambda Q-\frac{XY(X+2Y)}{27}v^2 .
\end{align*}
The necessary and sufficient condition for two components with means along $v$ is that both matrices be positive definite for some $X,Y$. The realizing parameters are
\[
 \begin{array}{c|cc}
       &1&2\\ \hline
 \text{weight}&X/(X+Y)&Y/(X+Y)\\
 \text{mean}&Yv/3&-Xv/3\\
 \text{covariance}&P_1/X&P_2/Y .
 \end{array}
\]
To verify necessity, any centered pair of distinct means along $v$ takes this form upon ordering them. The weights are forced by the mean equation. Writing $P_1=XA_1$ and $P_2=YA_2$, the required variance and third moment give
\begin{align*}
 P_1+P_2&=(X+Y)(C-XYv^2/9),\\
 YP_1-XP_2&=(X+Y)\lambda Q\\
 &\quad-XY(Y^2-X^2)v^2/27 .
\end{align*}
The second equation follows by cancelling $v$ in the cubic. This system has determinant $-(X+Y)$ and solving it gives the displayed formulas. Reversibility proves sufficiency.

By (7) any pair realizing a nonzero cubic uses one of its real factors. The rescaling preserves the factor direction and for each factor small amplitudes are possible, by the unrestricted construction. Denote the corresponding endpoint by $\lambda_v$. The global endpoint is the maximum of these finitely many numbers.

\section{The infinite threshold and its geometry}
After whitening, take $C=I$ and write $\nu=\|v\|^2$ for the squared norm of the coefficient vector. Whitening by an invertible substitution preserves strict positivity and takes hyperplanes to hyperplanes. Replacing $v,Q$ by $-v,-Q$ interchanges the two tests with $X,Y$ exchanged.

\begin{prop}\label{infty}
The endpoint $\lambda_v$ is infinite if and only if, after a possible orientation change,
\[
             Q\succeq0,\qquad \ker Q\subseteq \ker v .
\]
\end{prop}
\begin{proof}
Suppose the conditions hold. On $(\ker Q)^\perp$ the form $Q$ is positive definite, and $v$ vanishes on $\ker Q$. Hence $Q\succeq\epsilon v^2$ for some $\epsilon>0$. Let $\rho$ be its largest eigenvalue. For a given $\lambda>0$ choose $Y=\lambda\rho+1$ and then $X>0$ so small that
\[
 \frac{XY(2X+Y)}{27}\le\lambda\epsilon,\qquad
 \frac{\nu XY(X+2Y)}{27}\le\frac12 .
\]
It follows that $P_1\succeq XI$ and $P_2\succeq I/2$.

Conversely, adding the two positive matrices gives $XY\nu<9$. If $Q$ has a positive eigenvalue $p$ and a negative eigenvalue $-q$, then $P_1\succ0$ forces $X>\lambda q$ and $P_2\succ0$ forces $Y>\lambda p$. This bounds the amplitude. Thus an unbounded amplitude demands semidefiniteness. Orient so that $Q\succeq0$. If $z\in\ker Q$ but $v(z)\ne0$, testing $P_1$ at $z$ gives
\[
 Y^2<Y(2X+Y)<27\|z\|^2/v(z)^2 .
\]
Yet $P_2\succ0$ requires $Y>\lambda\rho$, where $\rho>0$. This contradiction proves necessity.
\end{proof}

For a positive semidefinite $Q$, the equality $Q(z)=0$ is equivalent to membership in its kernel. Thus the proposition implies that the real zeros of $T$ form exactly the hyperplane $v=0$ when $\lambda_v=\infty$. Conversely, if that hyperplane is the entire zero set then $v$ divides $T$ by polynomial restriction. Its quotient has a strict sign on each of the two open half-spaces by continuity. Since the quotient is even these signs agree. By continuity it is semidefinite and its kernel lies on the hyperplane. This completes the proof of Theorem \ref{amp}.

\subsection{What diverges in an all-scale family?}
For a fixed orientation with $Q\succeq0$ let $\rho>0$ be as above. The ratio of the smaller-coordinate weight to the other satisfies
\[
 \frac XY<\frac{9}{\nu Y^2}
           <\frac{9}{\nu\rho^2\lambda^2}.
\]
The first mean has norm at least $\lambda\rho\sqrt{\nu}/3$. Consequently unbounded amplitudes with two components require a rare component with a diverging mean. The order of the weight bound is attainable. Set $Y=c\lambda$ with $c>\rho$ and $X=b/\lambda$. Then $XY=bc$. In $P_1$ the negative multiple of $v^2$ is
\[
 \frac{bc}{27}(2b/\lambda+c\lambda).
\]
Choose $b>0$ small enough that for $\lambda\ge1$ this is at most $\lambda\epsilon/2$. The corresponding term of $P_2$ has operator norm at most
\[
   \lambda\,\nu bc(b+2c)/27,
\]
which can be made less than $\lambda(c-\rho)/2$ simultaneously. Both tests pass, with $X/(X+Y)=b/(b+c\lambda^2)$. The constants depend on the particular factor. This establishes the exact exponent even when $Q$ has a nontrivial kernel contained in $\ker v$.

\section{Sharp finite amplitudes}
Let the coordinates be $(x,y)$ with $x$ a unit coordinate and $y$ in its orthogonal complement. For a nonzero quadratic $q(y)$ write
\[
 p=\max(0,\lambda_{\max}(q)),\quad
 b=\max(0,-\lambda_{\min}(q)),\quad M=\max(p,b).
\]
\begin{prop}
For $T=xq(y)$ and $C=I$ the endpoint for means along $x$ is
\[
       \lambda_x=\frac{3\sqrt3}{\sqrt{M^2+2pb}}.
\]
This is also the unrestricted threshold if $q$ has no real linear factor.
\end{prop}
\begin{proof}
Both $P_i$ are block diagonal. The transverse tests require $X>\lambda b$ and $Y>\lambda p$. The remaining inequalities are
\[
 Y(2X+Y)<27,\qquad X(X+2Y)<27 .
\]
Their left sides increase in each positive coordinate. Thus a solution exists exactly when both inequalities are strict at the corner $(\lambda b,\lambda p)$, because then both coordinates can be increased slightly. This argument includes the case of a zero corner coordinate. Substitution proves the formula. Unique factorization gives the last assertion.
\end{proof}
A quadratic of rank at least three has no linear factor because a product of two linear forms has matrix rank at most two. For $\sum_i y_i^2$ in at least two variables the same conclusion holds over $\R$ by positivity. Every transverse positive semidefinite form has finite endpoint for the factor $x$ because its kernel contains the $x$-axis. This illustrates why semidefiniteness alone in Proposition \ref{infty} would be insufficient.

\subsection{Three orthogonal factors}
For $T=xyz$ one has $p=b=1/2$ and all three factors give the same threshold by symmetry. Hence the threshold is $6$. Below it choose $\lambda/2<X=Y<3$. The component means are $\pm(X/3)e_1$, the weights are equal and the conditional covariances are
\[
        I-(X^2/9)x^2\ \pm\ (\lambda/X)yz .
\]
Their transverse eigenvalues are $1\pm\lambda/(2X)$ and the axial eigenvalue is $1-X^2/9$. All are positive. At $\lambda=6$ the limiting choice $X=3$ makes the axial eigenvalue and one transverse eigenvalue zero. It solves the moment equations with singular matrices, but three components are necessary for strict positivity. The example $12xyz$ of \cite{g3} has twice this threshold.

\subsection{A repeated factor in two variables}
For $T=xy^2$ the factor $x$ has threshold $3\sqrt3$. For the other factor, use coordinates $(y,x)$ and let $v=y$, $Q=xy$. The matrices are
\[
 \begin{pmatrix}X(1-a)&\lambda/2\\ \lambda/2&X\end{pmatrix},
 \qquad
 \begin{pmatrix}Y(1-b)&-\lambda/2\\ -\lambda/2&Y\end{pmatrix}
\]
where $a=Y(2X+Y)/27$ and $b=X(X+2Y)/27$. Put $G=XY$. Positivity implies $a,b<1$. Since $a+b\ge2G/9$, multiplication of the two determinant inequalities gives
\begin{align*}
 \lambda^4/16
 &<G^2(1-a)(1-b)\\
 &\le G^2(1-G/9)^2\le(9/4)^2 .
\end{align*}
The last bound maximizes a parabola for $0<G<9$. Thus $\lambda<3$. Conversely, $X=Y=\sqrt{9/2}$ makes both determinants positive for every $\lambda<3$. Therefore this direction has threshold $3$, and the larger value $3\sqrt3$ is the exact unrestricted threshold.

Every nonzero binary cubic has a real linear factor. Restricting to a unit circle produces opposite signs at antipodal points, or a zero already, and a real zero direction gives a factor by homogeneity. Hence every nonzero binary cubic has slice rank one. Three positive components suffice, and $6xy^2$ proves they can be necessary. In one variable every nonzero cubic has zero set the origin, so two always suffice at nonzero amplitude.

\subsection{A tilted factor}
For more general $Q$, write it in the orthogonal splitting determined by a unit $v$ as
\[
       Q=\begin{pmatrix}d&z^{\mathsf T}\\z&B\end{pmatrix}.
\]
Set $D_1=XI+\lambda B$, $D_2=YI-\lambda B$ on the transverse space. Completing the square shows that one must have $D_1,D_2\succ0$ and
\begin{align*}
 X+\lambda d-\frac{XY(2X+Y)}{27}
    &>\lambda^2 z^{\mathsf T}D_1^{-1}z,\\
 Y-\lambda d-\frac{XY(X+2Y)}{27}
    &>\lambda^2 z^{\mathsf T}D_2^{-1}z .
\end{align*}
These conditions also suffice. In particular the axial coefficient $d$ enters with opposite signs. Ignoring the mixed vector $z$ would enlarge the feasible set. For the repeated factor in the previous example $B=0$ and $d=0$, so discarding $z$ would remove every constraint involving $\lambda$.

For a fixed $\lambda$ one can reduce the test to a search over $X$ alone. Suppose $D_1\succ0$ and set
\[
 u=X+\lambda d-\lambda^2 z^{\mathsf T}D_1^{-1}z.
\]
Necessarily $u>0$. The first inequality then forces
\[
 0<Y<Y_0=-X+\sqrt{X^2+27u/X}.
\]
Expanding $XY(X+2Y)$ gives $X^2Y+2XY^2$. The second inequality asks for positivity of
\[
 G_X(Y)=Y(1-X^2/27)-2XY^2/27-\lambda d
                -\lambda^2z^{\mathsf T}D_2^{-1}z .
\]
On $Y>\max(0,\lambda\lambda_{\max}(B))$ it is strictly concave. Indeed, in an eigenbasis of $B$ the last term is a sum of negative multiples of reciprocal positive affine functions, and the quadratic has negative second derivative. A solution exists for this $X$ if the interval up to $Y_0$ is nonempty and the supremum of $G_X$ there is strictly positive. This supremum is obtained from one-sided limits and at most one interior stationary point. This gives an exact one-dimensional outer feasibility criterion even for nonorthogonal factors.

\appendix
\section{A finite calculation for the reflection boundary}\label{app}
For $k=n+2$ let $m=\binom{n+2}{2}$ and $N=km$. We give one determinant certificate in each dimension listed below. We use the prime $65521$, verified by trial division in the listing. Each row corresponds to one direction $x$. Summing degrees zero through four, the single-component expression at unit weight is
\[
 u=1+l+l^2+q+l^3+3lq+l^4+6l^2q+3q^2 ,
\]
where $l$ is the mean in this direction. Use the coefficients of $x_ax_h$ for $a\le h$ as the quadratic parameters of $q$, absorbing the factor two on off-diagonal entries. This is invertible in both characteristic zero and the field used below.

The derivative with respect to a component weight is $u$. At unit weights the other derivatives are
\begin{align*}
 x_a(1+2l+3l^2+3q+4l^3+12lq),\\
 x_ax_h(1+3l+6l^2+6q).
\end{align*}
The $N$ evaluations are linear functions of the polynomial coefficients of the mixture moment map. An invertible matrix of these derivatives therefore suffices. In particular we do not assume interpolation at arbitrary directions.

\begin{center}
\begin{tabular}{rrr}
\toprule
$n$ & $N$ & determinant modulo $65521$\\
\midrule
7 & 324 & 10236\\
8 & 450 & 21743\\
9 & 605 & 53103\\
10 & 792 & 57691\\
11 & 1014 & 18911\\
12 & 1274 & 18083\\
13 & 1575 & 63520\\
14 & 1920 & 16859\\
15 & 2312 & 4252\\
16 & 2754 & 7496\\
\bottomrule
\end{tabular}
\end{center}

Every entry is obtained by reducing an integer evaluation, so nonvanishing modulo this prime implies nonvanishing over $\C$. These are evaluations for free weights, before normalization. The weight values used here sum to $k\ne0$. No covariance sign restriction is needed to show a polynomial minor is nonzero. The real positive model, being open, also meets the resulting full rank locus.

\subsection{Reproduction}
The complete C++17 listing below runs the dimensions consecutively. The state of the generator continues across dimensions. Its values specify a deterministic point and directions, so the conclusion requires no probabilistic estimate. Use a 32-bit unsigned type and a signed long long of at least 64 bits. The quadratic evaluation before reduction sums at most $136$ products of three residues, below $4\cdot10^{16}$. The powers used in the other expressions are reduced before forming $r^2$, and elimination uses products of two residues. Thus the signed intermediate values fit. The unsigned update implements reduction modulo $2^{32}$.

Rows below a pivot are updated only in the remaining columns. This suffices since future pivot searches do not read discarded columns. The product of pivots with a minus sign per swap is the determinant. A missing pivot terminates the calculation before the corresponding row of the table could be output.
\begingroup\small\linespread{1.01}\selectfont
\begin{verbatim}
#include <algorithm>
#include <cstdio>
#include <vector>
using namespace std;
const int p=65521;
int draw(){
    static unsigned state=47;
    state=(1664525u*state+1013904223u)&0xffffffffu;
    return (state>>8)%p;
}
int red(long long x){return x%p;}
int inv(int x){
    int r=1;
    for(int a=p-2;a;a>>=1){
        if(a&1)r=red(1LL*r*x);
        x=red(1LL*x*x);
    }
    return r;
}
int main(){
    for(int d=2;d*d<=p;d++)if(p%d==0)return 1;
    for(int n=7;n<=16;n++){
        int k=n+2, m=(n+1)*(n+2)/2, N=k*m;
        vector<vector<int>> A(N,vector<int>(N));
        for(int j=0;j<k;j++){
            vector<int> b(m);
            for(int& x:b)x=draw();
            for(int i=0;i<N;i++){
                // Direction is shared across components.
                static vector<vector<int>> X;
                if(j==0 && i==0)X.assign(N,vector<int>(n));
                auto& x=X[i];
                if(j==0)for(int& a:x)a=draw();
                long long l=0,q=0;
                for(int a=0;a<n;a++)l+=1LL*b[a]*x[a];
                int c=n;
                for(int a=0;a<n;a++)
                    for(int h=a;h<n;h++)
                        q+=1LL*b[c++]*x[a]*x[h];
                l%=p;q%=p;
                long long r=l*l%p,s=l*r%p;
                int u=red(1+l+r+q+s+3*l*q
                          +r*r+6*r*q+3*q*q);
                int v=red(1+2*l+3*r+3*q+4*s+12*l*q);
                int w=red(1+3*l+6*r+6*q);
                c=j*m;
                A[i][c++]=u;
                for(int t:x)A[i][c++]=red(1LL*v*t);
                for(int a=0;a<n;a++)
                    for(int h=a;h<n;h++)
                        A[i][c++]=red(1LL*w*x[a]*x[h]);
            }
        }
        int det=1;
        for(int i=0;i<N;i++){
            int t=i;
            while(t<N && A[t][i]==0)t++;
            if(t==N)return 2;
            if(t!=i){
                swap(A[t],A[i]);
                det=p-det;
            }
            det=red(1LL*det*A[i][i]);
            int z=inv(A[i][i]);
            for(int a=i+1;a<N;a++){
                int f=p-red(1LL*A[a][i]*z);
                for(int h=i+1;h<N;h++)
                    A[a][h]=red(A[a][h]+1LL*f*A[i][h]);
            }
        }
        printf("%d %d %d\n",n,N,det);
        fflush(stdout);
    }
}

\end{verbatim}
\endgroup


\clearpage\begin{thebibliography}{9}
\bibitem{afs} C. Am\'endola, J.-C. Faug\`ere and B. Sturmfels.
Moment varieties of Gaussian mixtures.
\emph{Journal of Algebraic Statistics} 7 (2016).
\href{https://arxiv.org/abs/1510.04654}{arXiv:1510.04654}.
\bibitem{ars} C. Am\'endola, K. Ranestad and B. Sturmfels.
Algebraic identifiability of Gaussian mixtures.
\emph{International Mathematics Research Notices} (2018).
\href{https://arxiv.org/abs/1612.01129}{arXiv:1612.01129}.
\bibitem{homo} D. Agostini, C. Am\'endola and K. Ranestad.
Moment identifiability of homoscedastic Gaussian mixtures.
\href{https://arxiv.org/abs/1905.05141}{arXiv:1905.05141}.
\bibitem{b} A. Taveira Blomenhofer.
Gaussian mixture identifiability from degree 6 moments.
\href{https://arxiv.org/abs/2307.03850}{arXiv:2307.03850}.
\bibitem{g4} P. Graham.
Gaussian mixture moment varieties through order four.
\href{https://hexagonmath.org/2612.00437v1}{Hexagon 2612.00437v1}, preprint.
\bibitem{g3} P. Graham.
Gaussian mixture length at order three equals one plus slice rank for complex covariances.
\href{https://hexagonmath.org/2612.00466v1}{Hexagon 2612.00466v1}, preprint.
\bibitem{hl} M. Hochster and D. Laksov.
The linear syzygies of generic forms.
\emph{Communications in Algebra} 15 (1987).
\href{https://doi.org/10.1080/00927872.1987.10487449}{doi:10.1080/00927872.1987.10487449}.
\end{thebibliography}
\end{document}